\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz,fancyhdr,hyperref}
\definecolor{ink}{RGB}{22,63,94}
\definecolor{teal}{RGB}{3,102,100}
\definecolor{mist}{RGB}{229,242,240}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=ink,pdftitle={A 568/477 upper bound for thrackles via cycle overlaps and dual cuts},pdfauthor={Xidan Song}}
\newcommand{\hd}[1]{\section*{\color{ink}\large #1}}
\newcommand{\sub}[1]{\par\textbf{\color{teal}#1}\enspace}
\newcommand{\T}{\Theta(2,10,10)}
\newcommand{\V}{\Theta(4,6,10)}
\newcommand{\U}{\Theta(4,4,12)}
\newcommand{\A}{\Theta(3,7,11)}
\newcommand{\B}{\Theta(2,8,12)}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\color{ink}\fontsize{20.74}{24}\selectfont\bfseries A 568/477 upper bound for thrackles\\via cycle overlaps and dual cuts\par}
\vspace{7pt}
{\large\bfseries Xidan Song}\\[3pt]
School of Computer Science, Wuhan University\\
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{liuqingdamafen@whu.edu.cn}
\quad\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}}\\[4pt]
{\small 29 December 2026 \enspace$\cdot$\enspace
\href{https://doi.org/10.5281/zenodo.25752803}{doi.org/10.5281/zenodo.25752803}}
\end{center}
\begin{abstract}
We prove that a thrackle with $n\ge7$ vertices and $m$ edges satisfies
$477m\le568(n-1)-12$. For a bipartite thrackle with $n\ge13$ we obtain
$477m\le568(n-2)-24$. The proof excludes $\Theta(2,10,10)$ and
$\Theta(3,7,11)$ by finite searches on crossing signs and orders. In particular,
two distinct twelve-cycles share at most one edge. We cut the parity embedding
along the dual graph induced by the twelve-faces. Developing triangulated
regions on the icosahedron controls the equality cases of the resulting
face count. We also give a lower bound on the number of edge-disjoint
copies of $\Theta(2,8,12)$ in terms of the edge density. The proof is
computer-assisted, with partial formalization in Lean 4.
\end{abstract}
{\small\textbf{MSC 2020}\quad 05C10, 05C35 \qquad
}
\hd{1 \quad Results}
A thrackle is a drawing of a finite simple graph by simple arcs in the plane, equivalently on the sphere. Adjacent edges meet only at their common endpoint. Independent edges cross properly once. We work in general position. Write $\Theta(p,q,r)$ for three internally disjoint paths of lengths $p,q,r$ between two common ends.

Conway's conjecture asks whether $m\le n$. The passage from a drawing to a surface embedding goes back to work on thrackles and generalized thrackles [LPS, CN]. Fulek and Pach [FP, FP2] related improvements of the edge bound to finite exclusions. Recent computations include the $87/70$ decagon bound [D] and Houlberg's $29/24$ estimate [H]. Filkovi\'c [F, Theorems 1.1 and 1.2] obtained the coefficient $6/5$. In the corresponding face count the critical average face length is twelve. A once-subdivided hexagonal grid patch approaches that average and has many pairs of bounded faces sharing two edges [H, F]. This example concerns the face restrictions alone.

In [S] we proved that two twelve-cycles share at most three edges, restricted the crossing signs in the two-edge case, and obtained a packing of overlapping twelve-cycles near $6/5$. The general two-edge case remained open. The first step here completes that search, including the ordinary matrices left by [S]. It also excludes $\Theta(3,9,9)$ by shortening. A second search controls a different pair of cycle lengths. The new packing concerns a ten-cycle and a fourteen-cycle.

\sub{Theorem 1 (cycle intersections).}No thrackle contains $\T$ or $\A$. Two distinct twelve-cycles share at most one edge. If they share an edge, their intersection consists of that edge and its ends. Two cycles of lengths ten and fourteen share at most two edges. If they share two, their intersection is a path of length two.

\newpage
\sub{Theorem 2.}Let $m$ and $n$ be the edge and vertex counts of a thrackle. Take $\chi=1$ for $n\ge7$. For bipartite graphs with $n\ge13$ one may take $\chi=2$. Set $N=n-\chi$. Then
\[
 \boxed{\displaystyle m\le \left\lfloor\frac{181N-4\chi}{152}\right\rfloor .}
\]
Let $K$ be the number of distinct subgraphs isomorphic to $\B$ and $\nu$ their maximum edge-disjoint packing size. With $b_1=60$, $b_2=105$,
\[
  2K,\quad 60\nu\ \ \ge\ \ 105(21m-25N)+b_\chi .
\]
For bipartite graphs $60\nu$ can be replaced by $40\nu$. Consequently $K=0$ implies $21m\le25N-1$.

\sub{Theorems 3 and 4.}Under the same hypotheses, we obtain successively
\[
   781m\le930N-20\chi , \qquad\boxed{\displaystyle 477m\le568N-12\chi .}
\]
Along any sequence with $n\to\infty$ and $m/n\to568/477$, Theorem 2 gives
\[
 \liminf K/n\ge35/106,\qquad \liminf\nu/n\ge7/636 .
\]

For bipartite graphs the last lower bound improves to $7/424$. The limit statements are conditional on the existence of such a sequence. They follow by dividing the finite inequalities by $n$ and using $105(21\cdot568/477-25)=35/53$.

\sub{A face-length consequence.}For a connected core of positive excess with $f$ faces, the proof of Theorem 4 uses its actual Euler characteristic $\chi$. Since $n+f=m+\chi$, the result is equivalent to
\[
           2m\ \ge\ (12+44/91)f+24\chi/91 .
\]
This supplies sufficient restrictions for the gap asked for in [F, Section 5, Question 2]. It leaves open the general exclusion of two twelve-cycles meeting at a single vertex. The improvement of the coefficient over $6/5$ is $22/2385$. For $n<7$, [F, Theorem 1.1] gives $m\le n$ componentwise, so $477m\le568n$ holds for all $n$.

\sub{Proof organization.}The next subsection reduces the overlap statements and spacing estimates to specific forbidden graphs. Appendices A and B give the finite arguments for the auxiliary graphs and $\T$. Sections 2--4 treat $\A$. Sections 5--8 prove Theorem 2 without any icosahedral development. Sections 9--11 prove Theorems 3 and 4. The second bound in Theorem 2 also gives a conditional improvement when $\B$ is absent. We do not exclude $\B$ in general.

\hd{1.1 \quad From cycles to short contacts}
Work in a connected component with more edges than vertices and delete leaves repeatedly. Use $n,m$ locally for the remaining core. In the parity embedding every edge band has a half-twist. Capping the boundary curves gives the sphere for a bipartite core and the projective plane otherwise. With $\chi$ the corresponding Euler characteristic, there are $f=m-N$ faces, of total length $2m$. We use [F, Theorem 1.1, Section 4] in the following form.

\begin{itemize}\setlength{\itemsep}{1pt}
\item[$\bullet$] Every connected subgraph on at most sixteen vertices has at most one cycle. Two even cycles of lengths at least six meeting in just one vertex have total length at least 24.
\item[$\bullet$] Facial lengths are even and at least six. Boundaries through length sixteen are distinct simple cycles. Faces with lengths summing to at most 22 are vertex-disjoint. Lengths across an edge sum to at least 24.
\end{itemize}

Write $D(p,q,j)$ for two disjoint cycles of lengths $p,q$ joined by a path of length $j\ge1$ otherwise disjoint from them. Appendix A excludes $\V$, $\U$, $D(6,8,5)$ and $D(6,6,6)$. Both $\U$ and $D(6,8,5)$ were treated in [S]. Earlier computations of small bipartite cores include the work of TianSha [T], which [S] credits in particular for $D(6,8,5)$. We give cycle-table computations of these cases to avoid calling the earlier SAT checks in this reduction.

\sub{Doubling from a low-degree vertex.}Restrict first to the indicated subgraph. We use Woodall's doubling operation [W] in the form of [F]. For an edge $uv$ directed towards a trivalent end $v$, use the terminal split of [F, Section 4.1, Fig.~6]. At $u$ start the copy immediately clockwise from the original. The construction in [F] is stated with three rays at the starting point. With one or two rays, omit the missing rays in this disc. The copy and original are incident, and neither crosses a ray retained at $u$. In the strip the copy crosses the same transverse arcs in the same order. At $v$ write $e$ for the old edge, $e'$ for the copy and $x,y$ for the other rays, labelled so that $e,x$ and $e',y$ stay incident. The new independent crossings in this disc are $(e,y),(e',x),(x,y)$. These pairs were incident before the split, and the simple graph has no other edge from $u$ to $v$. Thus the split preserves the thrackle conditions.

For a common path of length at least two, duplicate a terminal edge towards its pole. This changes $\Theta(a,b,c)$ into $\Theta(a-1,b+1,c+1)$ and preserves the two lengths $a+b,a+c$. For a cycle with a pendant path, duplicate consecutive edges towards the cycle, starting at the root. Each adds two edges to the cycle. The last step may start at a leaf. Doubling a path joining two cycles up to their meeting point uses [F, Lemmas 4.2--4.3].

Call faces of lengths $6,8,10$ short and faces of lengths $d\ge14$ long. For each distinct short neighbour of a long face $F$, record $(p,s)$, its length and the number of sides of $F$ opposite it. We have $1\le s\le p$ and $p+d\ge24$. The only extra numerical caps we use are
\[
\begin{array}{c|rrrr}
(d,p)&(14,10)&(16,8)&(16,10)&(18,6)\\ \hline
s\le&3&3&6&3 .
\end{array}
\]
The last two follow from [F, Proposition 4.6]. To see the first, cut a fourteen-cycle at all visits to a ten-cycle. Each excursion of length $j$ off the latter has $10+j-1\ge17$, so $j\ge8$. With any shared edge there is exactly one excursion, hence the entire intersection is a path of length $s\le6$. If $s\ge4$, shorten it to four edges. At each step double a terminal common edge towards its pole, splitting that pole as in [F, Section 4.1]. Each other path gains one edge and the common path loses one. This gives $\V$. The same reasoning for an eight-cycle and a sixteen-cycle gives $j\ge10$ and, if $s\ge4$, yields $\U$. For a pair of twelve-cycles a shared edge gives one excursion of length at least six. Shortening to two shared edges when possible gives $\T$, excluded in Appendix B. In this last case the hypothesis of a shared edge is essential to the excursion count. Two length-six excursions would otherwise use exactly twelve edges. This proves the twelve-cycle part of Theorem 1.

\sub{Spacing.}Write $\omega(p)=6-p/2$. Distinct faces of lengths $p,q\le12$, at least one short, are at distance at least $\omega(p)+\omega(q)$. Indeed doubling a shortest joining path of length $\ell$ gives cycles of lengths $p+2\ell,q$ meeting in a single vertex. Thus $p+2\ell+q\ge24$. Mark each side of $F$ facing a neighbour of length at most twelve by that neighbour's identity. Between consecutive distinct identities reserve $\omega(p)$ and $\omega(q)$ intervening sides at the two ends. Each short identity needs this reservation at least once at each end. With only a single short identity and no others, use $s+12-p\le12$. Hence the number $t_F$ of sides opposite twelve-faces satisfies
\[
 0\le t_F\le E_F=d-\sum_{(p,s)}(s+12-p).
\]

The two distance bounds for the pairs $(6,6)$ and $(6,8)$ improve from six and five to seven and six, respectively. Equality in the original bound would exhibit one of the two forbidden graphs $D(p,q,j)$ from Appendix A. The spacing argument only needs the unstrengthened bounds except where we explicitly use these two improvements.
\hd{2 \quad Three paths and the missing signs}
Orient $A,B,C$ from the first pole to the second with lengths $3,7,11$. Index $X=A\bar B$ in its cycle direction by $0,\ldots,9$, so $B_b=-X_{10-b}$ for $1\le b\le7$. Write $C_i$ for the edge labelled $10+i$, $0\le i\le10$, and let $Y=A\bar C$. Reflection fixes the first counterclockwise order to $(0,9,10)$. The other is $(2,3,20)$. Indeed $C$ crosses $X$ $11\cdot10-4=106$ times. Its two sectors have the same checkerboard colour, and the prescribed side of $A$ alternates colour at each step since each edge crosses seven edges of $X$. The $3\cdot7=21$ changes and the reversal of incoming and outgoing roles at the terminal pole give the same pole order in arm labels.

For independent directed edges $i,j$, write $s(i,j)=1$ if their outgoing germs followed by their incoming germs in the same order occur counterclockwise, and $-1$ otherwise. Encode a positive sign as bit one. Reversing either argument, interchanging arguments or reflecting negates the sign. Reversing both directions preserves it. As in Appendix A, a word records signs on independent pairs in upper triangular order. We use the covering tables of Appendix A with $1\,528$ labelled words for $X$ and $1\,336\,028$ for $Y$.

Exchanging the poles reverses all three directions without a mirror. On $X$ it sends $i$ to $2-i\bmod10$, hence flips $s(0,2)$. Retain the negative sign, leaving $764$ and $668\,014$ words respectively. The cycles share only this one independent pair. There are $\binom{21}{2}-18-2\binom32=186$ independent pairs. The two cyclic words cover $35+77-1=111$ of them. Twelve additional pairs involve $B$ and a terminal edge of $C$. Outside $X,Y$ all unknowns are the signs between $B$ and $C$.

\sub{The central path.}Begin the eighteen-cycle $B\bar C$ at $-C_0$. In forward order its first nine edges are
\[
  -C_0,\ B_1,\ B_2,\ B_3,\ B_4,\ B_5,\ B_6,\ B_7,\ -C_{10}.
\]
Read the same path in reverse with reversed edge directions for the other search. In forward order add $-C_9,\ldots,-C_3$ and in reverse order add $C_1,\ldots,C_7$. Each resulting path has sixteen edges. We read all pairs at linear separation at most ten on each. Denote a matrix entry by $s(C_i,X_{10-b})$. On the forward path this is $s(-C_i,B_b)$ and on the reverse path it is $s(C_i,-B_b)$.

\sub{Coverage.}For $1\le i\le9$ the linear separations in the two paths, when present, are $18-i-b$ and $i+b$. The forward path reads all columns for $i=8,9$ and the reverse path reads all for $i=1,2$. For $3\le i\le7$ the resulting conditions are $b\ge8-i$ and $b\le10-i$. Their union covers every column. Their intersection has exactly three columns per row. The two paths thus determine $39+39-15=63$ signs once their overlap agrees. The terminal rows were fixed at the start.

\hd{3 \quad Eleven-edge windows}
\begin{center}
\begin{tikzpicture}[x=.54cm,y=.43cm]
\foreach \b in {1,...,7}\node[ink,font=\small] at (\b,0){$\b$};
\foreach \i in {1,...,9}{
 \node[ink,font=\small] at (0,-\i){$\i$};
 \foreach \b in {1,...,7}{
  \pgfmathtruncatemacro{\s}{\i+\b}
  \def\shade{mist}
  \ifnum\s>10 \def\shade{ink!65}\fi
  \ifnum\i>7 \def\shade{ink!65}\fi
  \ifnum\i>2 \ifnum\i<8 \ifnum\s>7 \ifnum\s<11 \def\shade{teal}\fi\fi\fi\fi
  \fill[\shade] (\b-.46,-\i-.46) rectangle (\b+.46,-\i+.46);
 }}
\node[anchor=west,text width=8.7cm,align=left,font=\small] at (9,-1){Rows index $C_i$, columns index $B_b$. Each cell is one crossing sign.};
\foreach \h/\clr/\txt in {3/mist/Reverse path only,4.4/teal/Both paths,5.8/ink!65/Forward path only}{
 \fill[\clr] (9.3,-\h-.4) rectangle (10.1,-\h+.4);
 \node[anchor=west,font=\small] at (10.45,-\h){\txt};}
\node[anchor=west,text width=8.7cm,align=left,font=\small] at (9,-8){The fifteen teal cells are compared before joining. Together the two paths cover all 63 entries of this array.};
\end{tikzpicture}
\end{center}
\sub{Local records.}For each word on a nine-edge path keep all crossing comparisons common to its realizations. Grow one edge at a time through the boundary sides of the current face. Try each segment of an edge still to be crossed, counting both sides of bridges. The partial planarization is connected and the face with sides separated is a disc. Exposing any drawing in this order recovers a branch. For two disjoint paths start with a crossing of their first edges in either orientation. Reverse signs and comparisons along an edge stored backwards.

On four edges try all signs and orders compatible with fixed rotations. In the planarization let $\rho$ rotate darts at vertices and $\alpha$ interchange the darts of a segment. Require the number of cycles of $\rho\alpha$ to be $2-V+E$ by Euler's formula. The planarization is connected since every pair of edges meets. Remove incompatible rows and propagate any comparison common to the remaining rows. An empty table or contradictory comparisons reject a branch. By induction every drawing survives.
\sub{Path table.}The $14\,006\,550$ nine-edge records have $20\,776$ words. Adjacent windows must agree in signs and orders on their eight-edge overlap. For three successive windows require a single middle record admitting both neighbours. This yields $132\,184$ adjacent word pairs and $831\,072$ triples. An adjacent pair lacks only the sign $(0,9)$ in its ten-edge path. Trying both values and enforcing the common comparisons and four-edge tests leaves $137\,026$ signed ten-edge states.

For eleven edges the missing signs are $(0,9),(1,10),(0,10)$. Try the surviving choices for the first two and both values for the last. Impose all three windows' comparisons and four-edge propagation. We obtain $922\,664$ transitions on $657\,534$ triples. Each transition appends an edge to a ten-edge state, recording its signs against the preceding ten edges wherever independent. Every genuine path gives such a walk. In particular, using a common middle realization for a triple is sound even though we allow different realizations of a window in different triples. The actual restriction realizes them all.

\hd{4 \quad Exhausting the completions}
\sub{Terminal data.}For each $X$ enumerate all masks of signs against $X$ of $C_0$, $C_{10}$ and a single interior edge, omitting incident bits. Use the available nine-edge paths and four-edge tests. There are respectively $2\,850$, $2\,242$ and $172\,608$ masks summed over all $X$. The interior test applies to any position since that edge in isolation has no endpoint on $X$. For the two terminal edges together try both values of their mutual sign and repeat these tests. This gives $8\,976$ initial records. Each fixes the central path and, in addition to $s(0,2)$, five signs in $Y$, the four independent terminal signs against $A$ and the mutual sign.

\sub{Extensions.}For each direction choose every ten-edge state extending the central path. Use the transitions of Section 3 for the six remaining steps. On the first three added edges the $B$ bits are all available. Try all eight possible masks against $A$ per added edge. At step three the sign against the initial edge of the central path is at distance eleven and is tried separately. Apply the available path, disjoint-path and four-edge tests on $X$, the terminal edges and these extra edges at each step. Also test the first new edges of both sides together, recording permitted projections to $Y$. Only existence of a supporting pair is required.

At later steps keep each partial row if some permitted interior mask extends it. Starting at step three, test for support in the $Y$ table with the fixed terminal data. Separate partial tests may use different supporting words. This relaxation can only add records. At the final join we require one common $Y$ word. The final lookup per direction uses $21$ signs among eight consecutive $C$ edges, two more against the opposite terminal, the separately tried sign and nine signs against $A$. Join the two lists on the same $Y$ and the fifteen common bits of Section 2. Check all nine interior rows as complete masks and restore the $186$ signs of the graph. All tests use restrictions of a putative drawing, so the join contains every possibility up to the stated symmetries.

\sub{Final tests.}Use all $672$ pairs of vertex-disjoint paths of total length eight meeting all three arms, then all $51$ simple paths of length nine up to reversal. Merge their common comparisons and propagate on all $\binom{21}4=5\,985$ four-edge sets.
\begin{center}\small
\begin{tabular}{lr}
\toprule Stage&Records\\\midrule
Complete assignments after mask tests & 294,122,200\\
After disjoint paths & 9,129,551\\
After nine-edge paths & 6,174,309\\
After four-edge propagation & 0\\\bottomrule
\end{tabular}
\end{center}
An actual drawing would supply an order in every local table, agreeing with every comparison imposed from a different restriction. Induction on the number of imposed comparisons preserves these orders. The last count therefore excludes $\A$. By Section 1.1, the intersection of a ten-cycle with a fourteen-cycle sharing an edge is a path of at most three edges. Three would give precisely $\A$. This proves Theorem 1.

\hd{5 \quad Additional restrictions on facial walks}
Strip leaves in a connected component with more edges than vertices. For this core use local counts $n,m$ and let $\chi$ be the Euler characteristic of its parity embedding, two on the sphere in the bipartite case and one on the projective plane otherwise. With $N=n-\chi$ there are $f=m-N$ faces of even lengths at least six, summing to $2m$. Faces through length sixteen bound distinct simple cycles [F, Lemmas 4.4--4.5]. Write $x$ for the total number of short faces, $y$ for the number of long faces, and $z$ for the number of twelve-faces. Thus $x+y+z=f$.

At a long face $F$ list its $k_F$ distinct short neighbours by pairs $(p,s)$ of length and number of common sides. By Section 1.1, $s\le p$, $p+d\ge24$. For $(d,p)=(14,10),(16,8),(16,10),(18,6)$ first use caps $3,3,6,3$. Theorem 1 eliminates the first cap's equality case. Write $t_F$ for the number of sides facing twelve-faces. By Section 1.1,
\[
  t_F\le E_F=d-\sum(s+12-p).
\]
This follows by reserving $6-p/2$ sides at each end of a short contact block. The distance between distinct boundaries of lengths $p,q\le12$, at least one short, is at least $12-(p+q)/2$, by path doubling [F]. For two sixes the distance is at least seven, and for a six and an eight it is at least six, by Appendix A and Section 1.1. Thus two-entry lists of those types require $d-s-v\ge14,12$ respectively, with $s,v$ the two contact sizes.

\sub{Complete contacts.}Omit $(6,6)$ at $d=20$ and $(8,8)$ at $d=18$. Suppose all edges of a short cycle $Q$ occur on $F$. Each occurs once since the opposite face is simple. Mark just the sides shared with $Q$. A nonempty gap between successive marked sides is a nonbacktracking walk off $Q$ with endpoints on $Q$. Together with $Q$ it contains at least two cycles, since an excursion into a tree cannot return without backtracking. By [F, Theorem 1.1] its length is at least $18-p$. The gap contributes at most its length minus one new vertices. There cannot be two gaps since $d<36-p$. Thus one gap of length $h=d-p$ starts and ends at the same root of $Q$, with no internal visit to $Q$ by the same length bound.

Its trace has at most $h\le14$ vertices and is unicyclic by [F]. It follows a stem of length $j$, goes $r$ times around a cycle of length $c$, then returns along the stem. For $r\ge2$ we have $j+c\le h/2$, giving two cycles on at most sixteen vertices with $Q$. For $r=1$ the cycle is even and has length at least six by the exclusion of four-cycles [F, Lemma 2.5]. Doubling the stem yields two even cycles meeting at one vertex with total length $p+2j+c=d<24$, also impossible by [F]. Here and below a zero stem needs no doubling.

\hd{5.1 \quad Two further types of contact lists}
\sub{Two complete sixes at length 26.}By the gap bound each complete contact occupies a consecutive block. Thus the remaining two walks are shortest paths of length seven joining the same two roots. If distinct, follow them from the first root to their first divergence and then to their first reunion. Distances from the root agree at common vertices by shortestness. We obtain a stem of length $j$ and a simple even cycle of length $c$ with $2j+c\le14$. The paths avoid both six-cycles internally. The cycle is even because the diverging subpaths have equal lengths and it has length at least six since four-cycles are forbidden. The stem argument gives the same contradiction as above.

If the paths coincide they are traversed in opposite directions. At each internal vertex both sectors between the two path edges are used, forcing degree two. At a root the short face and the two passages of $F$ use all three sectors between the three edges. The other six-cycle vertices have degree two as well. The entire core is therefore $D(6,6,7)$, two six-cycles joined by seven edges. Set this case aside. It has $(n,m,\chi)=(18,19,2)$ and
\[
  181N-152m=8,\qquad 25N-21m=1.
\]

\sub{Partial contacts.}Omit the following exact two-entry lists. The last column gives the minimum possible length of either transition between the two short cycles.
\begin{center}\small
\begin{tabular}{clc}
\toprule
$d$& Contact list & Distance\\\midrule
18&$(8,3),(8,7)$ or $(8,4),(8,6)$ or $(8,5),(8,5)$&4\\
18&$(8,7),(10,5)$&3\\
20&$(6,5),(10,7)$&4\\\bottomrule
\end{tabular}
\end{center}
The unmarked lengths force two shortest transitions with no remaining gaps. Each short contact is therefore a proper path with distinct ends. The transition paths have distinct ends on each short cycle and avoid both cycles internally. If they met, their parts up to an internal meeting point would contain a path of length at most six joining the two ends on the first short cycle, off that cycle. Indeed each initial part has length at most three and one can discard loops. This path with the first cycle has at most $p+5\le13$ vertices and at least two cycles, contradicting [F].

Consequently the two transitions together with the complementary arcs on both short cycles form a simple cycle. Its length is respectively $14,12,12$ in the three rows. It shares a nonempty path with the first short cycle, and the two lengths sum to at most $22$. Doubling the common path yields the forbidden pair of even cycles meeting at one vertex [F, Section 4.1].

These arguments only require simple boundaries for the short faces. The longer facial walk is allowed to repeat vertices or to use both sides of an edge.

\hd{6 \quad Cutting along the twelve-faces}
Let $W$ be the subgraph of the embedded dual induced by the $z$ twelve-faces. It is simple by Theorem 1 and simplicity of the facial cycles. Write $e$ for its number of edges and $Z=12z-2e=\sum_F t_F$. No twelve-face meets a short face. Put $\delta_F=1$ if $k_Ft_F>0$ and zero otherwise. Let $q$ count disc regions complementary to $W$ containing no other dual vertex. Then
\[
 \sum_F(k_F+\delta_F)\le 2(x+y-\chi+z-e+q).
 \tag{1}
\]
Indeed, remove a thin open regular neighbourhood of $W$. The remaining surfaces have total Euler characteristic $\chi-z+e$. In a region with $v>0$ other vertices, $b$ boundary curves and Euler characteristic $\eta$, cap each curve with a disc, putting a marked point at its centre. Continue edges to these centres radially. Keep one edge per distinct short--long contact and one to a marked point for each long face with $\delta_F=1$. The simple bipartite edge bound on the capped surface gives $2(v+b)-2(\eta+b)=2(v-\eta)$. For a sphere with two vertices a single edge could violate this estimate. If one vertex is a marked point, $\delta_F$ rules it out. If $b=0$ the sphere is the entire surface and $f>2$. A lone vertex also causes no exception. Empty regions have nonpositive Euler characteristic except for discs, proving (1).

\sub{Counting marked corners.}We show
\[
 4z+e-2q\ge 7z/2,\qquad
 z+2a(z-e+q)\le aZ/2,\quad a=2/7 .
 \tag{2}
\]
The two forms are equivalent after substituting $Z=12z-2e$. Let $n_i$ count vertices of degree $i$ in $W$, let $h=n_{12}$, and set $I=z-h-n_0$. At each vertex of degree one through eleven mark one corner containing an edge to a long face. Marked corners lie on nonempty regions. Empty discs use at least three sides each, since a boundary of length zero or two in this simple graph would be an isolated vertex or edge with external incidences. Orient each boundary curve independently and assign to a mark its next band side. These sides are distinct, even on a nonorientable surface. Thus $R=2e-3q\ge I$.

Count both boundary sides next to each marked corner. A double count needs two marked endpoints. Both sides of one edge can be counted twice only if each endpoint has degree one, since there is just one marked corner per vertex. There are at most $n_1/2$ such edges. The number of edges between vertices of degrees one through eleven is $e-12h+e_{hh}\le e-9h$ by the simple surface edge bound on the degree-twelve vertices. Therefore
\[
 R\ge2I-e+9h-n_1/2,\qquad
 8R\ge9z-9n_0-e-n_1/2,
\]
where we added seven copies of $R\ge I$. Deleting isolated vertices and leaves gives $e\le3z-3n_0-2n_1$. Hence $5(3z-e)\ge9n_0+n_1/2$. Substitution into $4z+e-2q=4z-e/3+2R/3$ proves (2).

\hd{7 \quad Local face inequalities}
For now take $a=2/7$. At each long face let $h_i$ count entries $(10,i)$ if $d=14$ and zero otherwise. Write $H_i=\sum_F h_i$. Theorem 1 gives $H_3=0$. To exhibit the cost of this exclusion we allow such entries in the first two checks. Use the following charges to the long face for each short neighbour,
\[
 P(p,s)=\frac{s}{p}\big(1+2a+(12-p)L\big)+
 \begin{cases}b_s'/10 &p=8,\\0& p\ne8,\end{cases}
 \quad (b_1',\ldots,b_8')=(1,2,-1,0,1,2,0,0).
\]
We use $(L,r_2,r_3)=(29/14,0,4/7)$ and $(2,2/105,121/210)$. Each short face receives at least $1+2a+(12-p)L$ because its contact sizes partition $p$ and the adjustment has nonnegative sum on all $22$ partitions of eight. The assertion to check per long face is
\[
 B=1+2a+\max\{0,a E_F/2-a\mathbf1_{\{k_F>0\}}\}
    +\sum_{(p,s)}(P(p,s)-a)-r_2h_2-r_3h_3\ \le\ L(d-12).
 \tag{3}
\]
For $d\ge30$ both $a/2$ and $(P-a)/(s+12-p)$ are at most $c=(1+a+6L)/12$, by direct substitution for $1\le s\le p$. Then $1+2a+cd<L(d-12)$.

For $14\le d\le28$, start with the empty list and append admissible pairs in nondecreasing lexicographic order, allowing repetition and keeping $E_F\ge0$. Evaluate each prefix except the omissions of Section 5. The check in \texttt{ledger27.py} and a separate integer calculation in units of $1/1680$ give the following maxima. The final column is used in Section 9.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$d$&Lists&Kept&$\max B$ at $29/14$&$\max B$ at $2$&Extra slack\\\midrule
14&23&23&$29/7$&4&$5/18$\\
16&146&146&$1147/140$&$1117/140$&$1/8$\\
18&492&472&$3441/280$&$3351/280$&$19/144$\\
20&954&922&$13661/840$&$13271/840$&$145/432$\\
22&1683&1672&$279/14$&$271/14$&$29/36$\\
24&2914&2909&$73/3$&$496/21$&$59/108$\\
26&4949&4948&$566/21$&$2746/105$&$223/108$\\
28&8279&8279&$209/7$&$1014/35$&$119/36$\\\bottomrule
\end{tabular}
\end{center}
For the first two choices, equality in (3) occurs only on a fourteen-face with contact sizes $222,223$ or $233$. In each case the digits denote individual contacts with distinct ten-faces. With Theorem 1 only $222$ remains.

\hd{8 \quad Summation and packing}
Replace the maximum in (3) by the smaller $at_F/2-a\delta_F$. Let $S$ be the sum of the resulting nonnegative slack over long faces and put
\[
 J=2(x+y-\chi+z-e+q)-\sum_F(k_F+\delta_F)\ge0.
\]
Sum these inequalities, use the short-face receipts, and subtract the total short-face deficit $L\sum_{p<12}(12-p)$ from both sides, counting faces with multiplicity. Since the sum of facial lengths is $2m$, the result is
\[
 f+2a\chi+\underbrace{aZ/2-z-2a(z-e+q)}_{\displaystyle a(4z+e-2q)-z}
 +aJ+S-r_2H_2-r_3H_3\le L(2m-12f).
 \tag{4}
\]
For $a=2/7$ the underbraced term is nonnegative by (2). Using $f=m-N$ and $H_3=0$ gives
\[
 152m\le181N-4\chi,\qquad
 21m\le25N-4\chi/7+2H_2/105 .
\]
On the exceptional $D(6,6,7)$ the first inequality is exact. Replace $4\chi/7$ with $1$ in the second for this core only.

\sub{Restoring components.}Restoring a leaf increases $181N-152m$ by $29$ and $25N-21m$ by four. If at least one core is present, the local Euler characteristics sum to at least the chosen global $\chi$. Components with at most as many edges as vertices contribute nonnegative differences before subtracting the global characteristic. Hence $2H_2\ge105(21m-25N)+b_\chi$ for the sum of the counts on the cores. With no core, $m\le n$, and $29n\ge185\chi$ and $105(4n-25\chi)\ge b_\chi$ hold at the stated thresholds.

\sub{Packing.}Each counted contact is a copy of $\B$ by Theorem 1. The ten- and fourteen-cycles are unique in it and determine their faces, so $H_2\le K$. On each core the bipartite graph of the contacts has degrees at most five and three on the respective sides by the perimeter and spacing bounds. K\H onig's edge-colouring theorem yields a matching of size at least $H_2/5$ over the cores. In the full dual contract one edge for each matched pair and retain just the resulting vertices, removing loops and merging parallel edges. The resulting graph is six-colourable by the simple surface edge bound and greedy deletion. Indeed, every simple subgraph on $v\ge3$ vertices has at most $3v-3$ edges, hence a vertex of degree at most five. Smaller subgraphs pose no difficulty. On the sphere four colours suffice. Pairs of the same colour give edge-disjoint copies, since an edge in two unions of boundaries would have joined their dual pairs. Thus $\nu\ge H_2/30$ in general and $\nu\ge H_2/20$ on the sphere. If $K=0$, integrality and $b_\chi>0$ give $21m\le25N-1$. This proves Theorem 2.\hfill$\square$
\hd{9 \quad A further improvement from disc regions}
\sub{Theorem 3.}Under the hypotheses of Theorem 2,
\[
                         781m\le930N-20\chi .
\]
This improves the coefficient $181/152$ by $1/118712$.

We use (3) and (4) with
\[
 a=5/18,\qquad L=149/72,\qquad \beta=1/9,\qquad r_2=r_3=0 .
\]
Replace the octagon adjustment by $b'_s/9$. Its sum over any partition of eight is still nonnegative. Apply Theorem 1 before enumerating the fourteen-face lists, leaving thirteen. The last column of Section 7 gives the minimum slack in (3) after setting aside the list $222$ at length fourteen. For $d\ge30$ use $c=(1+a+6L)/12$ as in Section 7. We have $a/2\le c$, $P-a\le c(s+12-p)$ and $1+2a+cd+\beta\le L(d-12)$. For $222$ we have $E_F=2$. Its actual slacks for $t_F=0,1,2$ are $0,a/2,0$, respectively. Since $a/2>\beta$, a long face with slack below $\beta$ has type $222$ and $t_F\in\{0,2\}$.

\sub{Local contributions.}We use compact complementary surfaces obtained by deleting an open regular neighbourhood of $W$. Call one occupied if it contains a dual vertex outside $W$. For an occupied region $U$ let $v_U$ count these vertices, let $\eta_U$ be its Euler characteristic, and let $l_U$ be the number of retained edges in its capped graph from Section 6. Put $J_U=2(v_U-\eta_U)-l_U$. The proof of (1) gives
\[
 J=\sum_{U\ {\rm occupied}}J_U+
      \sum_{U\ {\rm empty,\ not\ a\ disc}}(-2\eta_U),
 \qquad J_U\ge0 .
\]
Indeed, $\sum_U\eta_U=\chi-z+e$, empty discs have total characteristic $q$, and each retained edge lies in exactly one capped graph. The terms from empty regions in this display are nonnegative. Write $S_U$ for the slack at long vertices of $U$. Thus the contributions $aJ_U+S_U$ of distinct occupied regions can be added.

Suppose $W\ne\varnothing$, and let $r$ count occupied discs. Section 10 will show
\[
                           aJ+S\ge\beta r.\tag{5}
\]
To see its consequence, write $D=3z-e$ and $R=2e-3q$. Section 6 gives $8R\ge6z+D-9n_0-n_1/2$ and $D\ge3n_0+2n_1$, whence $R\ge3z/4-D/4$. All complementary surfaces have boundary, and only discs have positive Euler characteristic. Hence
\begin{align*}
 r&\ge\chi-z+e-q=\chi-D/3+R/3
                  \ge\chi+z/4-5D/12,\\
 4z+e-2q&=4z-e/3+2R/3\ge7z/2+D/6 .
\end{align*}
The terms of (4) in addition to $f+2a\chi$ therefore sum to at least
\[
 (7a/2-1+\beta/4)z+(a/6-5\beta/12)D+\beta\chi=\beta\chi .
\]
When $W$ is empty the same terms are nonnegative directly. It follows that $f+2a\chi\le L(2m-12f)$. Substituting $f=m-N$ and multiplying by $36$ proves the claimed inequality for these cores. For $D(6,6,7)$ the difference $930N-781m$ is $41>40$. Restoration of leaves and components works as in Section 8, using $149n\ge950\chi$ at the stated thresholds.

\hd{10 \quad Why a disc cannot be tight}
Call an occupied region tight if $J_U=0$ and all its long vertices have type $222$ with $t_F\in\{0,2\}$. Each occupied disc that is not tight contributes at least $\beta$ with the parameters of Section 9, since $J_U$ is integral and $a>\beta$. We show that no occupied disc is tight. We prepare the proof also for an occupied annulus with the same tightness conditions.

\sub{A plane map from the capped graph.}
Capping either surface gives a sphere. Every short vertex of the region is a decagon with five distinct long neighbours. Indeed, all its sides must meet long vertices in this same region, each such neighbour using exactly two. Every long vertex has three distinct decagon neighbours. There is at least one long vertex, since a short vertex needs a long neighbour. In particular there are at least three decagons and five long vertices.

The retained simple bipartite graph $H$ has $2|V(H)|-4$ edges, counting the cap vertices in $V(H)$. It is connected. Otherwise two components incident with a common complementary region could be joined by an edge, interchanging the colour classes in one component as necessary. It has minimum degree at least two, by deleting a vertex of smaller degree and applying the same bipartite bound. Every face is a quadrangle by Euler's formula. Indeed, an immediate reversal in a facial walk would require degree one, and in a simple graph any repetition in a four-step boundary would force such a reversal. A long vertex with two sides facing twelve-faces meets just one cap. If it met two, the omitted edge to the other cap could be inserted using its original arc and the radial continuation in the capping disc. This would contradict equality in the bipartite bound. Consequently each edge of $H$ at a cap accounts for exactly two original incidences there.

Draw in every quadrangle the diagonal joining its two vertices on the decagon and cap side. Erase the old edges and the long vertices. The resulting map is connected because the neighbours of each long vertex are joined in cyclic order. Its faces correspond to long vertices. Indeed the triangular halves of the quadrangles at a long vertex join across the erased radii to make its polygon, with distinct boundary vertices because $H$ is simple. The polygons are triangles with no cap, or quadrangles $O A B D$ with exactly one cap $O$. Parallel edges in this new map are allowed.

In each such quadrangle insert the edge $AD$ inside it. Delete the caps and their incident edges. For each cap this merges the triangles $OAD$ into a distinguished face, leaving the triangles $ABD$. The remaining map is connected, since passages through a cap can be rerouted along its consecutive neighbours. Each new edge borders its distinguished face once, and the opposite side borders an ordinary triangle. All old edges that remain also lie in ordinary triangles. In particular there are no bridges or loops. There is one distinguished face per cap, of length equal to its degree in $H$, and their boundary edge sets are disjoint. There is one ordinary triangle per long vertex, and each remaining vertex belongs to exactly five ordinary triangles.

There is a related balancing problem for two exceptional faces in regular plane graphs [FKMQ]. Here it is the number of ordinary triangles at a vertex that is fixed. Vertex degrees can change on the distinguished faces, and parallel edges and contacts between the two boundaries must be allowed. We give the needed argument in full.

\sub{Blocks and boundary walks.}
We give the details for both one and two distinguished faces. Regard a parallel pair as a cycle of length two. Every block of the map has simple facial cycles in its induced plane embedding, allowing these digons. To see this, every edge is on a cycle, so there are no bridge blocks. A repeated vertex on a face of a block would allow a simple closed curve through that vertex, otherwise in the face, separating incident edges of the block on its two sides. That vertex would be a cut vertex of the block.

Fix a block $C$. A face of the full map incident with an edge of $C$ lies in one face of $C$. Its boundary walk, with the edges outside $C$ suppressed, runs round the entire boundary cycle of that face of $C$ exactly once. Indeed, each excursion outside $C$ returns to the same vertex, since a path outside the block between two distinct vertices of $C$ would enlarge the block. At this vertex the face of $C$ has a single sector. The next edge of $C$ is therefore the next one on its facial cycle, and no oriented edge side is used twice. Conversely, a side on any face of $C$ determines such a full face. This proves the claimed correspondence even if several other blocks attach at the same vertex on different sides.

For $j$ blocks the sum of their face counts is the face count of the map plus $j-1$, by Euler's formula and the block--cut tree. Each ordinary triangle lies in just one block. If $j>1$, every block meets a distinguished face along an edge, since some corner switches from that block to another, and no ordinary triangle switches blocks. With one distinguished face every block thus meets only that one. With two, the total number of incidences of blocks with distinguished faces is $j+1$, so just one block can meet both. In either case at least one leaf block meets only one distinguished face.

Use the cycle corresponding to that face as the outer boundary of the leaf block. The other faces form a triangulated closed disc. Every vertex has five incident triangles in this disc except the sole attachment, which lies on the boundary and has between one and four. Indeed every block at the attachment contains an ordinary triangle there. We next rule out this disc.

\sub{Development of a triangulated disc.}
Throughout, triangles have distinct vertices, but two different edges may have the same ends. Map an oriented triangle to an oriented face of a regular icosahedron. Across a shared interior edge send the next triangle to the other face at the image edge. The continuation is unique and preserves orientation. Around each interior vertex its five triangles develop once around the five-cycle in the target link, so the full labelling returns unchanged.

For path independence, draw the triangle adjacency graph through the midpoints of the interior edges. Its bounded complementary faces in the plane are the circuits at interior vertices. This follows by cutting each triangle into sectors at its centre and edge midpoints. The sectors at boundary vertices open to the exterior. Filling these circuits therefore kills all closed walks in the adjacency graph. The propagation gives a single map on the disc, including agreement along each boundary fan.

At a boundary vertex with five triangles the fan's two end edges map to the same target edge. Passing around the boundary except through the possible attachment shows that all boundary edges have one image $E$. At the attachment the fan thus starts and ends at the same point of the target link. Its size must be divisible by five, contrary to the range one through four. This excludes the leaf block and proves that the map in either construction has just one block. In particular all distinguished boundaries are cycles.

\sub{The one-cap case.}
The remaining triangles form a disc with five triangles at every vertex. Develop it as above. All boundary edges map to one edge $E$. Across each target edge other than $E$ the incident faces have equal numbers of preimage triangles by pairing across interior edges. The dual of the icosahedron stays connected after removing any two edges. Indeed the boundary edges of a nonempty proper set of its triangular faces form a nonempty even subgraph, of size at least three. Thus the multiplicity is a common integer $d$ and there are $20d$ triangles. Each of the ten target vertices outside $E$ has $d$ preimages, all interior, as one sees by counting the preimages of a single incident target face.

Let $k$ be the boundary length, the degree of the cap. Euler's formula and triangle incidences give
\[
                  10d+k\le V=1+(20d+k)/2 .
\]
Here the boundary has $k$ distinct vertices, also when it is a digon. Hence $k\le2$, and the absence of loops gives $k=2$.

The sole boundary component of the original disc region consequently encounters exactly four incidences to long faces. Trace this component on the regular neighbourhood of $W$. A sector at a dual vertex follows the part of the corresponding twelve-cycle between successive shared sides. A sector at an isolated vertex follows the whole cycle. Along a band the trace changes from one twelve-face to the next at the same primal endpoint of the shared edge. This last assertion is local to a rectangular neighbourhood of the primal edge and its transverse dual arc, so it also holds in the projective plane. Suppressing empty arcs yields a closed primal trail of four edges. Its edges are distinct, as each separates a twelve-face from a long face and has only one twelve-face side. A closed four-edge trail in a simple graph is a four-cycle, excluded by [F, Lemma 2.5]. This proves (5) and Theorem 3.\hfill$\square$

\hd{11 \quad Isolated twelve-faces and a stronger bound}
\sub{Theorem 4.}Under the hypotheses of Theorem 2,
\[
                      477m\le568N-12\chi .
\]
Set $a=3/11$, $L=91/44$, $\beta=2/11$ and $r_2=r_3=0$, retaining the octagon adjustment $b'_s/9$. The estimate of Section 9 for $d\ge30$ still holds. After Theorem 1 the only lists of length parameter $14\le d\le28$ with slack below $\beta$ in (3) are
\[
\begin{array}{c|c|c}
 d&\text{list}&\text{slack}\\\hline
14&(10,2),(10,2),(10,2)&0\\
16&(8,3),(8,3)&13/99\\
18&(8,2),(8,7)&14/99 .
\end{array}
\]
For the remaining lists the minimum slacks, in increasing order of even $d$, are
\[
 3/11,\ 29/99,\ 25/99,\ 137/396,\ 9/11,\ 37/66,\ 137/66,\ 73/22 .
\]
These are the same finite list checks as in Section 7 with the new parameters. For $222$ at $t_F=1$ the actual slack is $3/22$.

\sub{Regional dichotomy.}An occupied region is tight or contributes at least $\beta$ to $aJ+S$. A single unit of $J_U$ suffices. An octagon in either exceptional octagon list must meet a second long face, because the stated contact is incomplete. It lies in the same region and this second face cannot be of type $222$. If its own slack is below $\beta$, the two slacks sum to at least $26/99>\beta$. Finally, when every list is $222$, the sum of the $t_F$ in the region is even. Sum the even degrees of the ordinary dual vertices in the full dual, subtracting twice the number of internal edges, with loops counted. The remaining incidences are precisely those to twelve-faces. If any $t_F$ is odd, at least two are odd, paying $2\cdot3/22>\beta$. This proves the dichotomy.

\sub{Two caps.}
By Section 10 no occupied disc is tight. Consider a tight annulus with one boundary around an isolated vertex of $W$. That boundary has twelve incidences to long faces. Each retained cap edge accounts for two, so its cap has degree six. Denote the other cap degree by $k$. Apply the two-cap construction of Section 10. We have a connected plane map with two distinguished facial cycles of lengths $6,k$ and disjoint edge sets. All other faces are triangles, five incident at each vertex.

If the cycles are vertex-disjoint, these triangles form an annulus. Develop on its universal cover. The argument for discs applies there because loops are compact and the lifted triangulation is locally finite. More explicitly, the triangle adjacency graph together with the cells around interior vertices is a spine of the triangulated surface, obtained by trimming its boundary collar. Propagation round each such cell preserves the labelling. The remaining generator follows the boundary of length six. At a lift of each boundary vertex its fan of five triangles identifies the images of the two boundary edges. Hence the six successive edge images traverse one target edge in alternating directions. After the deck translation taking the initial edge to the next lift in this direction, its ordered endpoints have their original images. The translation preserves the orientation lifted from the annulus. The adjacent triangle is fixed by these ordered images and that orientation, so its full labelling returns unchanged. Uniqueness of propagation now gives a development on the annulus itself.

Suppose instead that the cycles meet in $j>0$ vertices. Regard their union alone as a connected plane graph. Besides the two distinguished faces it bounds $j$ open discs, by Euler's formula. Cutting both cycles at the common vertices gives $2j$ arcs, each having one side on a distinguished face and the other on a further disc. The two distinguished sectors at a common vertex are disjoint and each runs between the two edges of its own cycle. Thus each remaining sector runs from one cycle to the other. Every further disc uses at least two arcs, and hence exactly one from each cycle. For $j>1$ these two arcs have the same two distinct ends and no other common point. For $j=1$ use the two occurrences of the common point separately, one for each remaining sector. This also gives a closed triangulated disc, by cutting the vertex between its two fans. In each disc all interior vertices have five incident triangles. Internal vertices of the two boundary arcs have five as well. Develop each disc independently.

\sub{Multiplicity.}
In either case each developed piece has at most two target edges as images of its boundary, one per cycle represented there, by the full fans along the boundary arcs. These two images may coincide. The dual connectivity argument in Section 10 gives a common multiplicity $d_i$ for the twenty target faces in piece $i$. For either boundary label, at most $2d_i$ sides in the piece carry that label. Indeed, each side is incident with a triangle mapping to one of the two target faces at the corresponding edge, and such a triangle contributes at most one side there.

Use $T,V$ for the number of ordinary triangles and vertices in the original uncut plane map, and put $B=6+k$. Even when the cycles touch, we have $3T=5V$, $2E=3T+B$ and $V-E+T=0$. Thus
\[
 T=5B=20\sum_i d_i,\qquad
 6\le2\sum_i d_i=B/2,\qquad k\le2\sum_i d_i=B/2 .
\]
Both inequalities are equalities. Hence $k=6$ and the second boundary also has exactly twelve original incidences.

\sub{Removing isolated vertices.}
Remove the $n_0$ isolated vertices of $W$ to obtain $W'$, and put $u=z-n_0$. If $u=0$, then $e=q=0$ and the additional terms in (4) are nonnegative because $4a>1$. Suppose $u>0$. Restoring to the complement the small disc around each isolated vertex leaves the count $q$ of empty discs unchanged. Each restored disc lies in a region containing a long vertex, by the twelve incident edges at the isolated vertex. Write $r'$ for the number of occupied discs of $W'$, and $D'=3u-e$. As before,
\[
          r'\ge\chi-u+e-q=\chi-D'/3+R/3 .
\]
Select those occupied discs containing exactly one isolated vertex and giving a tight annulus on removal of its neighbourhood. Let their number be $b$. Each has exactly twelve incidences from $W'$ to long vertices.

Every other occupied disc contains at least two isolated vertices or contributes at least $\beta$ through its corresponding region of $W$. Indeed a disc with no such vertex cannot be tight, and a disc with one becomes an annulus. Removing disjoint open discs from a connected surface leaves it connected, so these region contributions are distinct. Since $4a-1=\beta/2=1/11$ we obtain
\[
               (4a-1)n_0+aJ+S\ge\beta r'-b/11 .\tag{6}
\]

\sub{Counting corners away from the selected discs.}
Let $M$ be the number of band sides on the selected boundaries. We have $M\ge2b$ since $W'$ has neither loops nor isolated vertices. In fact a boundary of two sides would traverse a single edge twice, since parallel edges are excluded. Its endpoints would both have degree one and would supply $22$ incidences, contradicting the count of twelve.

At each of the $I=u-h$ vertices of degree one through eleven mark one sector containing an edge to a long vertex, choosing an unselected region whenever possible. Let $P$ consist of the vertices forced to mark a selected disc and put $p=|P|$. Then
\[
                \sum_{v\in P}(12-d_v)\le12b .
\]
Each boundary curve admits its own direction of traversal, independently of the orientability of the surface. Assign to each of the $I-p$ remaining marks the side immediately following it. These sides are distinct and lie in occupied unselected regions. Since the empty discs use at least $3q$ sides, we have
\[
                         R\ge M+I-p .
\]
Now count both adjacent sides at each remaining mark. Even for a leaf these are distinct sides of its edge band. A side counted twice must belong to an edge with both ends outside the union $A$ of $P$ and the $h$ vertices of degree twelve. The number of such edges is
\[
 e-12h-\sum_{v\in P}d_v+e(W'[A])
 \ \le\ e-12h-\sum_{v\in P}d_v+3(h+p).
\]
To duplicate both sides of an edge, the unique mark at each endpoint must abut both sides, forcing both degrees to be one. There are at most $n_1/2$ such edges. It follows that
\[
 R\ge M+2(I-p)-e+9h+\sum_{v\in P}(d_v-3)-n_1/2 .
\]
Add seven copies of the first bound and use $e\le3u-2n_1$. This gives
\[
 8R\ge 9u-e-n_1/2+8M-12b\ge6u+4b .
\]
In particular $X=R-3u/4\ge b/2$.

\sub{Summation.}By (6) the additional terms in (4) are at least
\begin{align*}
 &(3a-1)u+aD'/3+2aR/3+\beta r'-b/11\\
 &\hspace{1em}\ge\beta\chi+D'/33+8X/33-b/11\ge0 .
\end{align*}
Thus $f+2a\chi\le L(2m-12f)$. Substituting $f=m-N$ and multiplying by $22$ proves $477m\le568N-12\chi$. For $D(6,6,7)$ we have $568N-477m=25>24$. The restoration in Section 8 applies, with $91n\ge580\chi$ when $m\le n$. This completes the proof of Theorem 4.\hfill$\square$
\hd{12 \quad Reproduction and scope}
The computation supplement contains the programs in \texttt{fan/} and \texttt{scan/}, and the earlier inputs under \texttt{R9/}. The following commands are run in its \texttt{search/} directory.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Command & Scope\\\midrule
\texttt{bash check.sh} & File integrity, recorded counters and face inequalities\\
\texttt{bash R9/check.sh} & Earlier short checks, including those of R8\\
\texttt{bash replay.sh tables} & Rebuild and compare all fifteen input files\\
\texttt{bash replay.sh controls} & Rebuild and run the auxiliary controls\\
\texttt{bash replay.sh all} & Also repeat the final search over all initial records\\
\texttt{bash replay.sh reordered} & In addition run the permuted search with full resets\\\bottomrule
\end{tabular}
\end{center}
\sub{Search.}Eight workers take initial records by index modulo eight. Each writes an individual row for each initial record, with cumulative counters. The two directions produced $1\,740\,916\,302$ and $1\,633\,331\,773$ path records. The replay compares all non-timing counters per initial record. A second run using a permuted order and full index resets reproduced the counters per record. Log checks alone verify coverage and arithmetic. They cannot establish the correctness of a pruning rule.

\sub{Controls.}A second growth order, starting in the middle, reproduces the nine-edge drawings, their common comparisons and the overlaps. Separate checks reconstruct the ten- and eleven-edge tables, the four-edge supports and the maps of signs and comparisons to the theta. For every retained $Y$ word a synthetic instance tests the two directions and the recovery of all $186$ signs. Local rejection is disabled only for this transport test. The controls do not constitute a second implementation of the entire search.

\sub{Exact arithmetic.}The face bounds were checked once with rational numbers and again with integer weights, scaled by $1\,680$ for Section 7, $4\,320$ for Section 9 and $15\,840$ for Section 11. The code does not verify the topological arguments. The bound at $25/21$ remains conditional on the absence of $\B$ in the relevant graph.

\sub{Independent checks.}A separate implementation joined nine-edge
windows in alternating directions. It recovered the ten- and fourteen-cycle
word sets using the same local tables. An independent initializer reversed
the path representatives and used $C_5$ in place of $C_1$ for the isolated
edge. It recovered the same $172\,608$ interior masks and $8\,976$ seeds.
For twelve seeds, direct comparison in the original array coordinates
reproduced the multiset of $5\,841\,516$ complete records. These checks
test indexing and pruning on actual records. The two complete schedules
share the main search code.

\hd{12.1 \quad What the Lean project proves}
The supplement uses Lean 4.19.0 and its standard library.
The reductions in Sections 5--11 have numerical counterparts in
\texttt{Patch}, \texttt{Zone}, \texttt{Development}, \texttt{Core} and
\texttt{Global}. For instance, with the incidence, perimeter and
region witnesses in \texttt{Core}, the theorem \texttt{Core.bound}
proves $477m\le568(n-\chi)-12\chi$. The declarations \texttt{general}
and \texttt{bipartite} assume a \texttt{Reduction} giving the cores
and the sparse remainder. The new \texttt{faceGap} uses a core
witness and Euler's identity. The packing results in \texttt{Palette}
also require the catalogue and its packing classes. In particular the
classes encode the outcome of the colouring argument. The construction
of these witnesses from an arbitrary drawing, including the topological
cut and the development, is mathematical work in the preceding sections.

For local tests, four edges with one incident pair have five independent
crossings. There are $2^5(2!)^2(3!)^2=4\,608$ sign and order choices.
The kernel checks the exact table of $928$ allowed codes and verifies
that signs alone force no individual comparison in this configuration.
This explains why retaining implications between comparisons is useful.
For four pairwise independent edges it checks containment of all
Euler-permitted orders in the masks used by the six-crossing rules,
over $2^6(3!)^4=82\,944$ inputs.

\begin{center}\small
\begin{tabular}{lr}
\toprule
Section 4 records and checks & Count\\\midrule
After the nine-edge paths & 6,174,309\\
First family checked in the kernel & 158,468\\
Remainder with executable trace checks & 6,015,841\\
Additional kernel family from this remainder & 756,350\\
Total in the main kernel family & 914,818\\
Outside that family & 5,259,491\\\bottomrule
\end{tabular}
\end{center}

The theorem \texttt{Jump.Bank.certified\_family} concerns distinct
sign arrays incompatible with the local constraints. The second
contribution is $673\,225+83\,125$. Matching these literal arrays
against the original $186$-bit keys is an external calculation.
The generic sparse checker has a soundness proof and a separate
hundred-row example, which we do not add to the main count.
The full trace check replays $212\,063\,301$ steps using $1\,154\,988$
distinct instruction sequences. Each step restricts a small table by
known signs and comparisons. A comparison shared by all remaining
rows can be imposed, and an empty table is a contradiction. The
C++ and compiled Lean checkers both start without any order assumptions
beyond the local tables. They checked all $6\,015\,841$ residual
rows. The $756\,350$ rows are included in that run.

The executable runs do not supply proof terms for the whole corpus.
The search coverage, drawing-to-record translation and correspondence
between external files and the formal model remain separate obligations.
The project contains source and scripts for clean kernel replay and
for the two executable checks. The companion traces are needed only
for the latter and for rebuilding the input correspondence.
\hd{A \quad Finite tests and auxiliary exclusions}
For independent directed edges $i,j$ write $s(i,j)=+1$ if the outgoing germs $i,j$ and then the incoming germs $i,j$ occur counterclockwise in that order. Otherwise write $-1$. Interchanging the arguments, reflecting the sphere or reversing one direction negates the sign. A word records positive signs as ones on independent pairs in upper triangular lexicographic order. A comparison $j\prec_i k$ means that $i$ meets $j$ before $k$. Reversing $i$ reverses the comparison.

\sub{Paths.}Grow one edge at a time in a connected planarization. When extending an arc, try each side of each segment on the boundary of its present face that belongs to an edge still to be crossed. Cross it, remove that edge from the pending set, and continue. Count the two sides of a bridge separately. End at a free tip when the set is empty. For two disjoint paths start with the crossing of their first edges in either orientation. The planarization stays connected, so the current face with its boundary sides separated is a disc. Exposing any drawing in the chosen order recovers one branch. For a path pair with shorter length at least two the stored first edge of that path is reversed. Transport signs and comparisons accordingly.

For each word keep all comparisons common to the records realizing it. Reject missing words and contradictory comparisons. The following tables were checked by a second growth order starting from the middle.
\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
Path lengths&9&1 and 7&2 and 6&3 and 5&4 and 4\\\midrule
Records&14,006,550&25,901,240&22,741,536&26,239,344&28,019,296\\
Words&20,776&42,736&62,200&80,344&89,152\\\bottomrule
\end{tabular}
\end{center}
\sub{Four-edge tests.}For any four edges list the possible signs and permutations of crossings on each. Planarize the record using the prescribed rotations at original vertices and alternating rotations at crossings. If $\rho$ rotates darts at vertices and $\alpha$ exchanges the two darts of a segment, count cycles of $\rho\alpha$ as faces. Every pair of edges meets, so the planarization is connected. Require $V-E+F=2$. Of the surviving rows retain only those compatible with the fixed signs and known comparisons. Reject an empty set, and propagate comparisons common to all remaining rows. Even partial propagation preserves every actual drawing, by induction.

\sub{Cycle tables.}We need coverage only. The eight-cycle table gives $64$ labelled words by growth and closure, with the last tip required to meet the starting vertex in its face. For ten edges, join all nine-edge windows, then test closure of a nine-edge drawing by the missing edge for each surviving word up to symmetry. This gives $1\,528$ labelled words [S]. For fourteen edges join cyclically consecutive nine-edge windows, keeping overlapping signs consistent. The $334\,473$ reduced records leave $27\,782$ after window comparisons and $24\,298$ after four-edge tests. Expanding starting positions, traversal directions and mirror images gives $1\,336\,028$ distinct labelled words. The following construction gives the sixteen-cycle table.

\hd{A.1 \quad Three cycles on twenty edges}
For sixteen edges use nine-edge windows $W_i$ starting at $i$ modulo sixteen. For lengths fourteen and sixteen one may put a window minimizing the pair (multiplicity, canonical word) first, in canonical orientation under reversal and reflection. Keep all ties. At length sixteen require that three consecutive words have a middle drawing whose two eight-edge ends agree in full order with the adjacent drawings on the overlaps. For an adjacent window pair, try both signs of the missing end pair on the resulting ten-edge path and propagate four-edge comparisons. Its sign is fixed in reverse order by $W_{i+8}$ at positions $1,8$. Opposite windows must also give opposite signs for their common diameter. Pairs of cyclic distance two through seven occur in consecutive windows, so all signs are determined. Enforce the window comparisons and four-edge conditions on the cycle. These necessary tests leave $728\,069$ rows. Trying all $16\cdot2\cdot2$ placements gives $46\,596\,416$ records with multiplicities, comprising $45\,622\,080$ distinct labelled words. See \texttt{R9/theta4610/c16} for the full recursion and checks.

Orient $A,B,C$ from one pole to the other. Write $X=A\bar B$, $Y=A\bar C$, $Z=B\bar C$, with indices starting at zero in the directed cycles. Normalize the first pole order to $(A,B,C)$ and the second to its reverse. Indeed, $C$ crosses $X$ evenly, so its end sectors have the same checkerboard colour. Each edge of $A$ crosses the rest of $X$ oddly. The colour on a fixed side changes at each step and $A$ has even length, giving the reversed rotation [S].

\sub{The graph $\V$.}Use lengths $4,6,10$ in order. On $X$ pole interchange with reflection sends $s(i,j)$ to $-s(3-i,3-j)$ modulo ten. This pairs its words without fixed points. On each of the $764$ representatives try all masks of signs of one $C$ edge against $X$, omitting incident bits. Test $C_0,C_9$ separately, and one isolated interior edge, using paths and four-edge tests. Test the two ends jointly with both mutual signs. This leaves $9\,058$ joint records and $172\,608$ permitted interior masks summed over $X$.

Join the three cycle words on equal signs in their shared paths, after transporting directions. For the mask of $C_i$ against $X_t$ use
\[
 s(C_i,X_t)=
 \begin{cases}
 s_Y(t,13-i)&t<4,\\
 s_Z(15-i,9-t)&t\ge4 .
 \end{cases}
\]
Index $Z$ against the $B$ signs and the two end masks on $B$. Join $Y$ on the $A$ signs, end masks on $A$, mutual end sign and the $36$ signs on $C$. These overlaps cover every independent pair. The $283\,457\,017$ full assignments leave $143\,796\,212$ after the interior mask tests. Applying the $642$ mixed disjoint-path restrictions meeting all three arms leaves $373\,443$. All $50$ nine-edge paths leave $345\,238$, and propagation on $\binom{20}4=4\,845$ four-edge sets leaves zero.

\hd{A.2 \quad A second theta and the two dumbbells}
\sub{The graph $\U$.}Take lengths $4,4,12$. Both $Y$ and $Z$ are sixteen-cycles. Group their labelled records by the $55$ signs on $\bar C$. The $3\,009\,606$ groups have size at most $359$ and supply $2\,483\,450\,420$ ordered pairs before symmetry. Exchanging the two short arms and reflecting complements the key. Interchanging the poles and reflecting reverses and negates its indexed signs. Keep minimal keys under these two operations, including ties. This leaves $621\,041\,627$ pairs. For $s(C_i,X_t)$ use $s_Y(t,15-i)$ for $t<4$ and $s_Z(15-i,7-t)$ otherwise. The decoder is checked against the directed input on every expansion.

Take all $64$ words on $X$. Check the three signs on each short arm, the two terminal masks and the mutual terminal sign, again using the tests on $X$ and its terminal edges. This leaves $92\,267\,815$ triples and the ten interior masks leave $72\,453\,110$. In turn the $598$ mixed disjoint-path tests, $40$ nine-edge paths and $4\,845$ four-edge tests leave $59\,534$, $50\,661$ and zero.

\sub{The graph $D(6,8,5)$.}Number the edges along the six-cycle, joining path and eight-cycle consecutively from zero. The two rotations can be set to $(0,5,6)$ and $(10,11,18)$ by independently labelling the cycles. Starting from the cycle of length $q=6$ or $8$, retain the first $t=(16-q)/2$ joining edges directed away from this cycle. Double them successively towards the cycle, splitting its terminal vertex at each step. The resulting sixteen-cycle consists of the original $q$ edges, $t$ outward edges and their returning copies in reverse order. Signs on originally independent pairs persist, with negation on reversing just one copy. The new crossings in a splitting disc involve originally incident pairs, which are ignored.

Read all sixteen-cycle records in this form, check the copy relations and retain each distinct projection to the cycle with its path. There are $4\,908$ left and $38\,200$ right words. Applying the available restrictions from $24$ nine-edge paths, $1\,091$ disjoint path pairs and $3\,876$ four-edge sets leaves $1\,934$ and $16\,196$. Reflection with reversal of both cycle labels pairs the left words without fixed points. For each of $967$ representatives join to every right word agreeing on the three signs among edges $7$ through $10$. Extend in order
\[
 11,\ 18,\ 12,\ 17,\ 13,\ 16,\ 14,\ 15.
\]
For each new edge try all masks against edges $0$ through $10$ consistent with the right word and single-edge tests. Inherit forced comparisons and apply the newly available restrictions. Every drawing survives on some branch. All $34\,618\,918$ last extensions of $882\,866$ prefixes fail. Finally, doubling the last joining edge of $D(6,6,6)$ towards one cycle produces $D(6,8,5)$. This proves all four auxiliary exclusions used in Section 1.1.

For the ten-cycle list an independent check starts with all $1\,648$
words allowed by overlapping nine-edge windows. Merging their forced
comparisons already leaves exactly the same $1\,528$ words. For
sixteen cycles the accompanying check projects all labelled records
onto their common signs on $\bar C$ and independently counts the
ordered pairs before and after symmetry reduction.
\hd{B \quad Completing the two-edge overlap of twelve-cycles}
Orient the three paths $P,B,C$ of lengths $2,10,10$ from the first pole to the second. Put $X=P\bar B$ and $Y=P\bar C$, where the bar reverses traversal. Label the edges in cycle orientation by $X_0,\ldots,X_{11}$, so $B_j=-X_{11-j}$. Label $C_j$ by $12+j$. Normalize the counterclockwise pole rotations to $(0,11,12)$ and $(1,21,2)$. These are forced up to reflection by the pole lemma [S, Section 2]. Indeed, the sectors of $C$ at the poles have the same checkerboard colour on the planarization of $X$, and the colour on a prescribed side alternates at each step of $P$.

The crossing sign $s(i,j)$ is positive if the outgoing germs of $i,j$ followed by their incoming germs in that order occur counterclockwise. Other crossings have negative sign. Set incident entries to zero. A twelve-cycle has 54 independent signs. We use the census of [S] with $42\,432$ labelled sign matrices, retaining all of them. When the second cycle is placed first, use $Y^*=-Y$ since interchanging $B,C$ requires reflection. Here $-Y$ negates its signs.

For scheduling only, call a matrix ordinary when its row sums alternate between $+1$ and $-1$. Put $A=\sum_{i=0}^{11}(-1)^i s(i,i+2)$ with indices modulo twelve. The final run includes all 240 ordinary matrices with $|A|=10$ and all 96 nonordinary matrices.

Use the path tables of Appendix A, their common comparisons and the
four-edge propagation there. For the selected trees of [S, Section 4]
we need only sign membership. A tree is grown from a first edge, always
attaching a new edge at a known vertex in an allowed sector and following
the same segment choices as for a path. In reverse, deleting a leaf
recovers the preceding partial drawing. The tree tests are therefore
necessary. We use only the fixed pole rotations when all three incident
edges of a pole are retained.

\sub{Reading a restriction.}Use the order of edges in the table. On reversal of an edge, negate its crossing signs and reverse all comparisons along that edge. Interchanging the arguments of $s$ also negates the sign. Reflection negates the signs but preserves order along a directed edge. Agreement of two local orders on their overlap is necessary even when neither order is uniquely determined.

\hd{B.1 \quad Joining the two cycles}

\sub{End data.}Write $M_j[i]=[s(C_j,X_i)>0]$. After exchanging the long paths and reflecting, denote the analogous masks by $N_j$. For each first matrix compute the end triples $(M_0,M_9,[s(C_9,C_0)>0])$ of [S, Section 4]. The $615\,638$ possibilities over all matrices use the single-edge tests, consistency with a second cycle, nine-edge paths and four-edge propagation. Extend the end data in the order $0,9,1,8$, trying all compatible masks. Use the opposite end triples as in [S] together with the newly available tree, path and four-edge tests. Call a surviving record consisting of the cycle, the four masks and the four independent mutual signs a profile.

\sub{Two adjacent interior edges.}For each matrix $W$ make a directed graph $G_W$ on twelve-bit masks. For a mask, test all twelve $P_1\sqcup P_7$ windows against the cycle and propagate on the cycle with the new edge. For a pair, put the two edges in path order, test the twelve $P_2\sqcup P_6$ windows and merge all forced comparisons. Propagate first on the 66 sets containing both new edges, then on all $\binom{14}{4}=1001$ four-edge sets. Keep the pair as a directed arc if it passes. This applies to every pair from $C_1C_2$ to $C_7C_8$, because their endpoints avoid $X$.

Only here may we move the window freely around the first cycle. For $W'_{ij}=mW_{b+di,b+dj}$ with indices modulo twelve and $m,d\in\{1,-1\}$, transport a bit at $b+di$ to $i$ and complement it when $md<0$. This accounts for mirror and traversal direction. There are 886 unrooted orbits and $2\,856\,654$ retained arcs on their chosen representatives.

\sub{The transpose constraint.}A pair of profiles is joined if all 34 independent signs on their ten common edges agree in the same orientation. Ten come from each cycle and fourteen cross between the two groups of four outer edges. In particular
\[
 N_j[11-i]=[-s(B_j,-C_i)>0]=[s(C_i,-B_j)>0]=M_i[11-j].
\]
For $2\le i,j\le7$ these entries form the only unknown block. The other six bits of each row or column, at cycle indices $0,1,2,3,10,11$, are fixed by the joined profiles. Thus the middle array must give walks $M_1,\ldots,M_8$ in $G_X$ and $N_1,\ldots,N_8$ in $G_{Y^*}$ simultaneously.

To see why this suffices for coverage, take any actual drawing. The four outer masks on each side survive every local test. Their ten shared edges agree after transport. Each adjacent pair of interior masks belongs to the corresponding directed graph, by restriction of the same drawing. Therefore joining the profiles and retaining the two walks cannot lose this drawing.

\hd{B.2 \quad Exhaustion of the remaining signs}
\begin{center}
\begin{tikzpicture}[x=.36cm,y=.36cm,font=\footnotesize]
\fill[ink!10] (0,0) rectangle (10,10);
\fill[mist](2,2) rectangle (8,8);
\draw[step=1,white,thin] (0,0) grid (10,10);
\draw[teal,thick] (2,2) rectangle (8,8);
\foreach \i in {0,...,9}{\node at (\i+.5,10.6) {\i};\node at (-.6,9.5-\i){\i};}
\node[ink] at (5,11.85) {$B_j$};
\node[ink] at (-1.9,5) {$C_i$};
\fill[white] (0,9) rectangle (1,10);
\fill[white] (9,0) rectangle (10,1);
\node[teal,fill=mist] at (5,5) {$6\times 6$};
\node[anchor=west,text width=9.55cm,align=left] at (12,5.3) {%
\textbf{The cross-sign array.} The two blank corner cells are incident pairs. The profiles fix all shaded outer cells and the signs against $P$. The central cells have the same values when read as rows on one side and columns on the reflected side.\par\smallskip
For each walk, propagate reachable mask sets from both endpoints within the prescribed six-bit classes. Enumerate the row walk in order. After each row, intersect every column's domain with the newly prescribed bit. At the last row, check all column adjacencies.};
\end{tikzpicture}
\end{center}
Any actual drawing supplies walks passing every one of these tests. For each complete array test the resulting 206 signs on the 116 selected nine-edge trees of [S] and on 1,216 selected pairs of disjoint paths of total length eight. These pairs use at least one edge of $B$ and at least two of $C$. The counts by shorter length are $320,378,348,170$. Merge forced comparisons from those path pairs, then from all 52 nine-edge paths. Finally propagate over all $7\,315$ four-edge sets. A drawing's own orders would survive every propagation step.

\sub{Coverage.}Pole exchange with reflection sends $W_{ij}$ to $-W_{1-i,1-j}$. This involution has no fixed matrix in the census. For two pole orbits one may put the earlier first, exchange poles if necessary, and allow \emph{both} readings of the second. Equal pole orbits are included. The ordinary class of [S] with $|A|\le8$ has $21\,048$ representatives, split into an initial family and its complement. For any pair involving the other 168 representatives we put one of these first and allow every second matrix. Thus the third run also covers pairs with two exceptional matrices.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
 & Initial family & Remaining ordinary & Exceptional first\\\midrule
First roots &8,778&12,270&168\\
Joined profiles &805,576,494&1,868,189,910&11,824,229\\
Both walks separately feasible &83,167,560&216,477,227&1,098,803\\
Complete arrays &40,421,844&100,101,623&716,896\\
After trees &13,645,281&31,965,359&133,458\\
After disjoint paths &547,720&603,481&1,725\\
After nine-edge paths &509,651&530,929&1,636\\
After four-edge tests &0&0&0\\\bottomrule
\end{tabular}
\end{center}
Counts refer to search records. No uniqueness up to graph isomorphism is needed. The three zero counts complete the computer-assisted exclusion of $\T$.\hfill$\square$
\sub{Repeat of the $\T$ search.}We used a second implementation for the entire join, completion and rejection stage. It reads the same input profiles and adjacency arcs, explicitly transports signed incidences and builds sorted forward and reverse adjacency lists. It enumerates successive columns with suffix support and checks the remaining rows in reverse order. At every complete array it reconstructs the signs and applies the tree, path and four-edge restrictions. For every first representative the join count and all five subsequent counters were checked against the archived run. The comparison file is used for assertions only.
\begin{center}\small
\begin{tabular}{lr}
\toprule
Quantity & Both implementations\\\midrule
First representatives & 21,216\\
Matched profile pairs & 2,685,590,633\\
Complete arrays & 141,240,363\\
After tree tests & 45,744,098\\
After disjoint-path tests & 1,152,926\\
After nine-edge paths & 1,042,216\\
After four-edge tests & 0\\\bottomrule
\end{tabular}
\end{center}
\sub{Controls on local tests.}Independent growth from middle edges reproduced every multiplicity and all $17\,735\,106$ common comparisons across the five path tables. The four-edge checker for $\V$ tested $36\,821\,016$ partial supports. An additional test supplied $22\,171$ synthetic inputs to the three-cycle join, recovering all $167$ signs of each. This tests transport and indexing without assuming the inputs have drawings. The programs also include separate checks for the tree and four-edge tables in this appendix.

The two implementations share the upstream tables. For $\V$ there is
one production search with the independent local checks described
above. These distinctions matter when assessing the computational
part of the proof.

\hd{Data, authorship and licence}
The article, source, computation supplement, Lean project and trace
archive are associated with
\href{https://doi.org/10.5281/zenodo.25752803}{doi.org/10.5281/zenodo.25752803}.
The earlier twelve-cycle article [S] is a separate work. The present
supplement carries its required census and endpoint inputs with
provenance. The numerical labels in directory names distinguish stages
of the computations.

Generative AI was used extensively in the mathematical investigation,
including conjecture development, proof construction, programming,
Lean formalization, testing, literature searches and manuscript preparation.
The automated checks have the scope described in Section 12.
The article is distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
Third-party material retains its original terms.

\end{document}